\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\hypersetup{pdftitle={Sharp detection windows under exponential contour growth},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb{R}}
\begin{document}
\PaperTitle{Sharp detection windows under exponential contour growth}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{7 December 2026}
\PaperTitleBlock
\begin{abstract}
We characterize the forward window widths that detect exponentially large weighted positive mass for a real function whose meromorphic Laplace transform has simple poles and satisfies exponential bounds on one left line and at suitable closing heights. The exact criterion depends on the squared envelope values for normalized octave pole counts up to a height proportional to the window origin divided by its width. A positive average cancels the unwanted poles in a finite rectangle, so individual residues may be arbitrarily large. We construct a transform with a linear pole count and bounded values on the closing contours for which every fixed compact positive smoothing leaves unbounded residues arbitrarily close to the rightmost pole abscissa.
\end{abstract}
\PaperFullLeanAssuranceStatus{Theorems 1 and 2 are candidate theorems, provisional results supported by written proofs and checked formal proofs. AI reviewers examined the proofs and exposition. Further mathematical examination remains part of the assurance needed to treat these results as established. No qualified human mathematical reading is documented.}

\section{The sharp window criterion}
A bound on the number of poles can control the length of the interval needed to detect a pole, provided the transform is controlled on suitable contours. The issue is how to use that control when two nearby poles have large opposite residues. We invert a positive average through a finite rectangle, cancelling every unwanted nonreal pole inside it. The main step is to damp the horizontal edges while keeping a positive contribution from the selected pole.

Fix \(0<B<2\), \(\theta<B\), a real number \(\alpha<B\), and a sequence of finite nonnegative numbers \(a=(a_j)_{j\ge0}\). We retain \(B<2\) for comparison with the predecessor class \cite{unbounded}. Call a real locally integrable function \(g\) on \([0,\infty)\) admissible if its Laplace integral
\[
 F(s)=\int_0^\infty e^{-su}g(u)\,du
\]
converges absolutely for \(\Re s>B\) and extends meromorphically to an open neighborhood of one closed strip \(\alpha\le\Re s\le c_0\), \(c_0>B\). In that strip its poles are simple and satisfy \(\alpha<\Re\rho\le B\) and \(\Re\rho\ge0\), and have supremum of their real parts equal to \(B\). Each bounded height range in the strip contains only finitely many poles, by meromorphy on a neighborhood of the corresponding compact rectangle. Upper poles have positive imaginary part. At real poles the residues are positive. Reality of \(g\) gives conjugation symmetry of the poles and residues. We assume, for constants \(K_0,K_1>0\) and \(A_0,A_1\ge0\), that
\begin{align}
 |F(\alpha+iy)|&\le K_0 e^{A_0|y|} &&(y\in\R),\label{left}\\
 |F(x\pm i\tau)|&\le K_1 e^{A_1\tau} &&(\alpha\le x\le c_0).\label{closing}
\end{align}
In \eqref{closing}, for every sufficiently large real \(T\), there must be a height \(\tau\in[T,2T]\) with the segments \(\{x\pm i\tau:\alpha\le x\le c_0\}\) free of poles and satisfying the bound. These constants and the choice of \(c_0\) may depend on \(g\).

For some \(C_g>0\) and all sufficiently large \(j\), require
\[
 n_j=\#\{\rho:2^j\le\Im\rho<2^{j+1}\}\le C_g2^j a_j .
\]
The count is over poles in the strip. Distinct poles sharing an ordinate are counted separately. Define
\[
 Q(T)=\left(1+\sum_{2^j\le T}a_j^2\right)^{1/2},\qquad
 I_\theta(U,h)=\int_U^{U+h}e^{-\theta u}\max(g(u),0)\,du .
\]
The sum defining \(Q(T)\) is empty for \(T<1\), so \(Q(T)=1\) there. A positive finite width \(H\) detects this class if for each member some \(d>0\) gives \(I_\theta(U,H(U))\ge e^{dU}\) for every sufficiently large real \(U\).

\begin{theorem}[Sharp window criterion]\label{thm:main}
A positive finite width \(H\) detects the class if and only if
\begin{equation}
 \lim_{\varepsilon\downarrow0}\limsup_{U\to\infty}
 \frac{Q(\varepsilon U/H(U))}{H(U)}=0 .\label{criterion}
\end{equation}
If this fails, one admissible function is strictly negative throughout a sequence of prescribed closed windows with origins tending to infinity. Every member admits some fixed detection length if and only if \(\sum_j a_j^2<\infty\).
\end{theorem}

For example, \(a_j=1\) is equivalent to an \(O_g(1+T)\) upper pole count up to height \(T\). Then \eqref{criterion} holds exactly when \(H(U)/\sqrt{\log U}\to\infty\). For sufficiency use \(Q(\varepsilon U/H(U))=O(\sqrt{1+\log U})\) for late \(U\) at each \(0<\varepsilon\le1\). For necessity, on a subsequence with \(H(U)\le C\sqrt{\log U}\), the numerator is bounded below by a positive multiple of \(\sqrt{\log U}\) for every fixed \(\varepsilon>0\), with the multiple independent of \(\varepsilon\).

The cutoff formula and its single-series obstruction were proved for absolutely summable expansions in \cite[Theorem 1 and Section 3]{unbounded}. Here the upper bound uses a finite contour and the finite positive filter of \cite[Lemma 1]{octave}. The close-pair example in Section~\ref{sec:pairs} shows that even fixed compact positive smoothing need not produce an absolutely summable residue expansion. In earlier work, Popov and Solodov \cite[Theorem 3]{popov} give lower bounds for positive and negative variation on intervals from \((1-\varepsilon)x\) to \(x\) in the measure variable. Fontinha, Buescu and Ramalho \cite[Section 4]{fontinha} derive bilateral transition formulas for infinitely many poles on one vertical line with hypotheses on principal-part summability and growth. The one-sided problem here uses octave counts and requires detection at every sufficiently late origin. For a broader class without the contour bounds, proportional windows occur in the one-sided pole-exclusion result of \cite[Theorem 1]{landau}.

\section{Detection at a given start}
The height in the contour proof depends on the available width. We first give a start-wise statement that also applies to fixed lengths.

\begin{proposition}\label{prop:start}
For each admissible \(g\) there is \(M>0\), depending only on \(B,C_g\), with the following property. For each fixed \(0<\varepsilon\le1\) there are \(U_0,h_0,d>0\) such that \(I_\theta(U,h)\ge e^{dU}\) whenever
\[
 U\ge U_0,\qquad h_0\le h\le U,\qquad M Q(\varepsilon U/h)\le h/8 .
\]
\end{proposition}

The onset \(U_0\) may be increased to \(h_0\) if necessary.

We use \cite[Lemma 1]{octave} in the following form. For fixed \(K>0\) there are a dyadic floor \(X_0\) and a span constant, both independent of the list. Any finite conjugation-symmetric list of targets in \(|\Re z|\le K,\ |\Im z|\ge X_0\), with \(r_j\) upper occurrences in octave \(j\), is annihilated by the multiplier \(\int e^{zv}\,d\mu(v)\) of a probability supported on a forward interval of length
\[
 O_K\left(1+\left(\sum_j(r_j/2^j)^2\right)^{1/2}\right).
\]
The lemma allows multiplicities and places no minimum separation on the targets.

\begin{proof}[Proof of Proposition~\ref{prop:start}]
\par\medskip\noindent\textbf{Choose a pole and a contour.}\enspace

Fix \(\varepsilon\) and choose
\[
 0<\delta<\min\{B-\max(0,\alpha,\theta),\,\varepsilon\log(2)/4096\}.
\]
Take a right inversion line \(c\) with \(B<c<\min(c_0,B+\delta)\). If there is a real pole above \(B-\delta\), select the largest such pole and write it as \(\rho_*=\beta+i\omega\) with \(\omega=0\). Otherwise choose an upper pole above \(B-\delta\) of least positive ordinate \(\omega\), breaking any tie by greatest real part \(\beta\). The supremum and local finiteness ensure existence. In particular \(\beta>\max(\theta,\alpha)\) and \(c-\beta<2\delta\). Write \(r_*\ne0\) for its residue.

Fix a source floor \(F_0\) above the counting onset, \(2\omega\), and \(2X_0\) for the lemma with \(K=B\). Then fix \(D\ge F_0\) large enough to exceed the onset in \eqref{closing} and to give \(e^{16(c-\beta)/D}\le3\). Request a good height for \(T=\max(D,\varepsilon U/(2h))\). It gives
\begin{equation}
 \varepsilon U/(2h)\le\tau\le\max(2D,\varepsilon U/h).
 \label{height}
\end{equation}
The selected pole is inside the rectangle. Call every nonreal pair inside it other than the selected pair unwanted, including pairs with real part below \(\beta\).

\par\medskip\noindent\textbf{Cancel the high sources.}\enspace

For each unwanted upper pole \(x+i\gamma\) with \(F_0<\gamma<\tau\), include \(x-\beta+i(\gamma+k\omega)\), \(k=0,\pm1\), and their conjugates in the target list. For \(\omega=0\) one pair suffices. Both \(x\) and \(\beta\) lie in \([0,B]\), so \(|x-\beta|\le B\), and each shifted upper ordinate is at least \(\gamma/2>X_0\). If \(p_j\) counts the high sources in octave \(j\), the new upper count is at most \(3(p_{j-1}+p_j+p_{j+1})\) there, with absent counts set to zero. Hence the $\ell^2$ norm of \(r_j/2^j\) is at most \(3(1/2+1+2)\) times that of \(p_j/2^j\). A target shifted beyond \(\tau\) is still paid for by its source octave. The resulting probability has span \(L_p\le M Q(\tau)\), with \(M\) depending only on \(B,C_g\) as claimed. By \eqref{height} and the hypothesis of the proposition,
\[
 L_p\le M Q(\varepsilon U/h)+M Q(2D)\le h/8+M Q(2D).
\]

\par\medskip\noindent\textbf{Damp before selecting the phase.}\enspace

Convolve with \(m=\lceil8\delta U/\log2\rceil\) uniform probabilities on \([0,16/\tau]\). Their span obeys
\[
 L_s=16m/\tau\le 256\delta h/(\varepsilon\log2)+16/D\le h/16+16/D .
\]
The resulting probability \(\mu\) has density at most \(\tau/16\), and the target zeros persist. For large \(U\) there are at least two uniform factors, so the density is continuous.

The phase must be chosen after the damping. Convolving later could erase the selected moment. The phase calculation below uses the mass of the already damped probability and works even when its selected moment is zero.

In the nonreal branch write \(P(y)=\int e^{iyv}\,d\mu(v)\) and reweight by \(1+\cos(\omega v-\phi)\). The resulting unnormalized moment at \(\omega\) is
\[
 P(\omega)+\tfrac12 e^{-i\phi}P(2\omega)+\tfrac12 e^{i\phi}.
\]
Averaging its squared modulus over the four quarter turns gives \(|P(\omega)|^2+|P(2\omega)|^2/4+1/4\). For one phase the modulus is at least \(1/2\). The mass after reweighting belongs to \([1/2,2]\), by positivity and the bound on the modulus. Normalize to a probability. Its moment at the selection has modulus at least \(1/4\), even if \(P(\omega)=0\). Its density is at most \(\tau/4\). The three shifts in the target list preserve all unwanted high zeros after reweighting. In the real branch keep \(\mu\), whose moment at zero is one.

The next step uses half-period shift averaging as in \cite[Theorem 1]{kozma} and \cite[Theorem 6.6]{kadlec}, with weights adjusted for the real parts.
For an unwanted low upper pole \(x+i\gamma\), \(0<\gamma\le F_0\), convolve with a two-point probability on \(0,\pi/\gamma\) of weights proportional to \(1,e^{-(x-\beta)\pi/\gamma}\). Its moment at \(x-\beta+i\gamma\) vanishes. A zero at the selected \(i\omega\) in the nonreal branch would require \(x=\beta\) and \(\omega/\gamma\) an odd integer. Minimality of \(\omega\) gives \(\gamma\ge\omega\) for \(x=\beta\). The only possible equality would duplicate the selected pole. These finitely many factors therefore preserve a fixed positive lower bound on the modulus at the selection. They cost a fixed span \(L_{\rm low}\). The resulting probability \(\nu\) with density at most \(\tau/4\) has multiplier \(V(z)=\int e^{zv}\,d\nu(v)\).

For \(\omega>0\), take \(t\in[U,U+2\pi/\omega]\) to align the phase of \(r_* e^{i\omega t}V(i\omega)\) to the positive real axis. For \(\omega=0\), use \(t=U\). The span \(L=L_p+L_s+L_{\rm low}\) is at most \(3h/16\) plus a fixed constant. Increase \(h_0\) so that \([t,t+L]\subset[U,U+h]\). In particular \(t+L\le 2U\).

\par\medskip\noindent\textbf{Invert on the finite rectangle.}\enspace

For \(\alpha\le x\le c\), \(|y|\ge\tau\) and \(k=0,\pm1\), we have \(|y+k\omega|\ge |y|/2\). The multiplier of one uniform factor at \(z=x-\beta+i(y+k\omega)\) has modulus
\[
 \left|\frac{e^{16z/\tau}-1}{16z/\tau}\right|\le\frac{\tau}{2|y|}.
\]
Reweighting uses three such arguments and costs a factor at most four, including normalization. The prefix and low factors have modulus at most \(e^{(c-\beta)(L_p+L_{\rm low})}\) in this strip. Thus
\begin{equation}
 |V(x-\beta+iy)|\le 4e^{(c-\beta)(L_p+L_{\rm low})}
     \left(\frac{\tau}{2|y|}\right)^m . \label{mult}
\end{equation}
In particular the horizontal estimates use \(F\) at the original heights \(\pm\tau\).

Set \(J(t)=\int e^{-\beta(t+v)}g(t+v)\,d\nu(v)\). Extend \(e^{-cu}g(u)\) by zero for negative \(u\). Then \(e^{-(c-\beta)t}J(t)\) is the convolution of that \(L^1\) function with the reflection of the continuous compact density \(e^{(c-\beta)v}d\nu(v)/dv\). Its Fourier transform, with convention \(e^{-iyu}\), is \(F(c+iy)V(c-\beta+iy)\). This is integrable by \eqref{mult} and absolute Laplace convergence. Fourier inversion at the continuous convolution therefore gives
\[
 J(t)=\frac{1}{2\pi i}\int_{c-i\infty}^{c+i\infty}
        F(s)e^{(s-\beta)t}V(s-\beta)\,ds .
\]
The two right tails, by integrating \((\tau/|y|)^m\), cost
\[
 O\!\left(e^{(c-\beta)(t+L)}\,\tau 2^{-m}/(m-1)\right).
\]
By \eqref{closing} and \eqref{mult} the horizontal edges cost
\[
 O\!\left(e^{(c-\beta)(t+L)-m\log2+A_1\tau}\right).
\]
Positivity and forward support give \(|V(\alpha-\beta+iy)|\le1\), so the truncated left edge costs
\[
 O\!\left((1+\tau)e^{-(\beta-\alpha)U+A_0\tau}\right).
\]
This is where the contour growth is paid for. Here \(c-\beta<2\delta\), \(t+L\le2U\), and \(m\log2\ge8\delta U\). Choose \(h_0\) larger if necessary so that \(A_1\varepsilon/h_0\le\delta\) and \(A_0\varepsilon/h_0\le(\beta-\alpha)/2\). By \eqref{height} all three errors are then exponentially small, uniformly over the stated windows, even when the fixed floor determines the height.

To display the orientations, write \(G(s)=F(s)e^{(s-\beta)t}V(s-\beta)\). Let \(R_{\rm tail}\) be the integral of \(G(s)/(2\pi i)\) over the two tails on \(\Re s=c\), both directed upward. The residue theorem on the finite rectangle gives
\begin{align*}
 J(t)={}&\sum_{\substack{\alpha<\Re\rho<c\\|\Im\rho|<\tau}}
           \operatorname{Res}_{s=\rho}G(s)+R_{\rm tail}\\
 &+\frac{1}{2\pi i}\left(
     \int_{\alpha-i\tau}^{\alpha+i\tau}G(s)\,ds+
     \int_{\alpha+i\tau}^{c+i\tau}G(s)\,ds+
     \int_{c-i\tau}^{\alpha-i\tau}G(s)\,ds\right).
\end{align*}
The moment zeros leave only the selected term or pair and other real poles in the residue sum. All the latter contribute positively because \(V\) is positive on the real axis. The selected contribution is \(2|r_*V(i\omega)|\) for a nonreal pair and \(r_*\) for a real pole. Thus \(J(t)\) is bounded below by some \(b>0\) for late \(U\). Finally
\[
 b\le J(t)\le \frac{\tau}{4}e^{-(\beta-\theta)U}I_\theta(U,h).
\]
Since \(\tau=O(1+U)\), any fixed \(d\in(0,\beta-\theta)\) works on sufficiently late windows. This proves the proposition.
\end{proof}

\section{The converse and fixed lengths}
Suppose \eqref{criterion} holds. Then \(Q\ge1\) forces \(H(U)\to\infty\). Put \(h=\min(H(U),U)\). Where \(H(U)>U\), the new ratio is \(Q(\varepsilon)/U\), so \eqref{criterion} also holds with \(h\). Choose \(\varepsilon\) small enough for \(M Q(\varepsilon U/h)\le h/8\) eventually. Proposition~\ref{prop:start} applies because \(h\to\infty\).

\begin{lemma}[Obstruction with controlled pole locations]\label{lem:obstruction}
Suppose \eqref{criterion} fails and \(H(U)\to\infty\). Fix \(\max(0,\alpha,\theta)<b<B\). There is a real, zero-remainder exponential series, strictly negative throughout the prescribed closed windows on a sequence of starts tending to infinity. The series has absolutely summable nonzero coefficients on distinct conjugation-symmetric nonreal exponents, locally finite in height, with real parts in \((b,B)\) of supremum \(B\). Every upper exponent in octave \(X=2^j\) lies in \([X,15X/8]\) in ordinate. Its upper count in octave \(j\) is at most \((112/r)2^ja_j\) for a fixed \(r>0\).
\end{lemma}

\begin{proof}
Use the allocation and recursion in \cite[Section 3 and Lemma 1 (Finite sign separation)]{unbounded}. Choose \(r>0\) below the failed double limit. At a qualifying start \(U\) of width \(h\), retain the octaves from the first unused octave through \(2^j\le T=\varepsilon U/h\). Their envelope norm \(A\) is at least \(rh/2\). The allocation \(b_j=56h a_j/A\) gives
\[
 m_j=\lfloor Xb_j\rfloor\le (112/r)Xa_j,\qquad
 m_j/(64h)\le 7X/8 .
\]
The second bound uses \(b_j\le56h\). In a nonempty band use \(m_j\) equally spaced nodes on \([X,X+m_j/(64h)]\), with both endpoints when \(m_j\ge2\) and only \(X\) when \(m_j=1\). All nodes therefore lie in \([X,15X/8]\). The Cauchy--Schwarz inequality gives
\[
 Z=\sum_j m_j\le56h\Big(\sum_{2^j\le T}4^j\Big)^{1/2}
 \le (112/\sqrt3)\varepsilon U .
\]

Start the real-part ladder at \(\beta_0=b\) and choose successive rungs strictly increasing to \(B\). At stage \(n\), write \(Z_n\) for the total node count and \(d_n=2^{-n}e^{-B(E_{n-1}+1)}\) for the weight, where \(E_{n-1}\) is the previous right endpoint and \(E_0=0\). The bound \(Z_n\le (112/\sqrt3)\varepsilon_n U_n\) allows one to take \(\varepsilon_n\) small relative to \(\beta_n-\beta_{n-1}\) and then choose a late start with
\(d_ne^{(\beta_n-\beta_{n-1})U_n-12Z_n}\ge3\).
The separation polynomial has coefficient mass at most one and is at least \(e^{-12Z_n}\) throughout the closed window. Hence the new block is at most \(-3e^{\beta_{n-1}u}\) there, the earlier blocks have total modulus at most \(e^{\beta_{n-1}u}\), and the later weights give total modulus at most \(\sum_{k>n}2^{-k}<1\). The sum is strictly negative even at the endpoints.

The weights are summable. Each block retains a nonzero coefficient by its positive separation bound. Disjoint stage octave ranges and distinct nodes in each band ensure distinct nonreal exponents and local finiteness in height. Discarding zero coefficients preserves the count bound and the ladder still has supremum \(B\).
\end{proof}

If \eqref{criterion} fails and \(H(U)\to\infty\), apply Lemma~\ref{lem:obstruction}. The construction has summable exponential coefficients, and the Laplace transform is their normally convergent partial-fraction sum off its simple poles. The line \(\alpha\) stays a fixed distance from all poles. At heights \(\tau=(31/16)2^j\) all poles are at vertical distance at least \(2^j/16\) from both horizontal segments. These heights meet every sufficiently large \([T,2T]\). Absolute coefficient summability therefore bounds the transform on all these contours, and also gives absolute Laplace convergence for \(\Re s>B\). This proves that the strictly negative closed windows furnished by the obstruction belong to the present class.

If \(H\) is bounded by \(M_0>0\) on a subsequence \(U_k\to\infty\), take \(0<\omega\) with \(\omega M_0<\pi/2\). Pass to a subsequence so that \(\omega U_k\bmod 2\pi\) converges. Choose \(\phi\) so that the limiting phase interval is centered at \(\pi\). Then \(e^{Bu}\cos(\omega u+\phi)\) is strictly negative on the closed windows along a late subsequence. Its two poles satisfy the contour assumptions, and the finite count fits every eventual envelope.

When \(Q\) is bounded, choose a sufficiently large constant \(h\) in Proposition~\ref{prop:start} with \(\varepsilon=1\). Conversely, when \(Q\) is unbounded, set
\[
 H_*(U)=\min\{U^{1/4},\sqrt{Q(\sqrt U)}\}.
\]
This tends to infinity. For each fixed \(\varepsilon>0\), eventually \(\varepsilon U/H_*(U)\ge\sqrt U\), so the ratio in \eqref{criterion} is at least \(\sqrt{Q(\sqrt U)}\) and tends to infinity. The resulting obstruction is negative on growing windows along a subsequence, which also defeats every fixed detection length for that member. This proves Theorem~\ref{thm:main}.

\section{A close-pair example}\label{sec:pairs}
If the residues could be made summable by a fixed compact positive average, one might recover detection from an exponential expansion. The next construction gives a single function that excludes that reduction for every such average. The key is to use many bands in each stage. A single close pair need not survive an arbitrary smoother, but a probability of fixed support cannot make all its moments tiny across all the bands.

\begin{theorem}[Failure of fixed positive smoothing]\label{thm:pairs}
There is an admissible \(g\) for \(B=1\), \(\theta=\alpha=0\), and \(a_j=1\), with unattained supremum \(B\) and bounded \(F\) on the left and on the good horizontal segments, with the following property. For every nonzero finite positive Borel measure \(k\) of compact support on \(\R\), extend \(g\) by zero on the negative axis and form
\[
 g_k(u)=\int g(u+v)\,dk(v),\qquad u\ge0 .
\]
The transform of \(g_k\) has unbounded residues at a sequence of simple poles whose real parts tend to \(1\). In particular \(g_k\) admits no absolutely summable exponential expansion with a pointwise remainder \(O(e^{\theta' u})\) for any \(\theta'<1\) if the exponents are distinct, have real parts in \([0,1]\), and are locally finite in height, meaning that only finitely many occur in each bounded height range.
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{A moment bound across a stage.}\enspace

For each \(n\ge1\), put \(h_n=n+2\) and assign the next \(4096h_n^2\) consecutive octaves to that stage, starting at \(j=4\). In octave \(X=2^j\) put \(m=X\) equally spaced nodes, including both endpoints, in \([X,X+X/(64h_n)]\). Let \(\Gamma_n\) be the set of stage nodes and \(Z_n=|\Gamma_n|\). We claim that every probability \(\mu\) on \([0,h_n]\) has
\begin{equation}
 \max_{\gamma\in\Gamma_n}|f(\gamma)|>e^{-10Z_n},
 \qquad f(z)=\int e^{izv}\,d\mu(v). \label{moment}
\end{equation}

The upper half-plane bound \(|f|\le1\) and \(f(i)\ge e^{-h_n}\) give
\begin{equation}
 \int_\R \frac{-\log |f(x)|}{\pi(1+x^2)}\,dx\le h_n. \label{poisson}
\end{equation}
Indeed, use \(z=i(1+w)/(1-w)\) to map the disk to the upper half-plane. The mean inequality for \(\log|f|\) on circles centered at \(w=0\) bounds the mean of the nonnegative loss by \(-\log|f(i)|\). Fatou's lemma gives the real-line integral, including possible boundary zeros. This is the logarithmic-integral step in \cite[Section 3]{unbounded}.

Suppose every stage node has modulus at most \(e^{-10Z_n}\). On a band of length \(w=X/(64h_n)\), the sum of the absolute Lagrange weights is at most
\[
 (m-1)^{m-1}\frac{2^{m-1}}{(m-1)!}\le(2e)^{m-1}.
\]
In units of the node spacing each numerator is bounded by \((m-1)^{m-1}\), while the denominators are \(l!(m-1-l)!\) for \(0\le l<m\). Interpolate real and imaginary parts to bound the complex remainder by \(2(h_nw)^m/m!\le2(e/64)^m\), using \(|f^{(m)}|\le h_n^m\) on the band. With \(m\le Z_n\), the sum of the interpolating polynomial bound and the remainder is less than \(e^{-m}\) throughout the closed band. There \(\pi(1+x^2)\le16X^2\), so this band's cost in \eqref{poisson} is at least \(mw/(16X^2)=1/(1024h_n)\). All the bands together cost at least \(4h_n\), a contradiction. This proves \eqref{moment} uniformly in the probability.

\par\medskip\noindent\textbf{Build the function and its actual poles.}\enspace

Put \(\beta_n=1-1/(n+1)\), \(A_n=e^{11Z_n}\), and
\[
 \Delta_n=\min\left\{\frac{2^{-n}}{Z_n A_n},\,\frac1{256h_n}\right\}.
\]
At each \(\gamma\in\Gamma_n\) use two upper poles \(z_{n,\gamma}=\beta_n+i\gamma\) and \(z_{n,\gamma}+i\Delta_n\) with residues \(A_n,-A_n\), and include their conjugates. The node spacing exceeds \(1/(64h_n)\), so the pair members are distinct from all other nodes. Both members stay in the original octave and their ordinates are below \(9X/8\). Define
\[
 g(u)=2\Re\sum_{n\ge1}\sum_{\gamma\in\Gamma_n}
          A_n e^{z_{n,\gamma}u}(1-e^{i\Delta_n u}),\qquad u\ge0 .
\]
Each grouped summand before taking \(2\Re\) has modulus at most \(A_n\Delta_n u e^u\). Since \(\sum_n Z_n A_n\Delta_n\le1\), the sum converges uniformly on compact intervals, with \(|g(u)|\le2u e^u\). Dominated integration for \(\Re s>1\) gives the grouped resolvent differences and their conjugate-pole terms. Each upper difference has modulus
\[
 \left|\frac{A_n}{s-z_{n,\gamma}}-\frac{A_n}{s-z_{n,\gamma}-i\Delta_n}\right|
 =\frac{A_n\Delta_n}{|s-z_{n,\gamma}|\,|s-z_{n,\gamma}-i\Delta_n|}.
\]
This gives normal convergence on compact sets off the locally finite list of poles and shows that the listed residues are actual, because after removal of the corresponding term the sum is holomorphic near each pole.

At \(x=0\) both distances are at least \(1/2\). At heights \(\pm(7/4)2^j\) both are at least \(2^j/4\), using the octave locations, independently of \(x\). These bounds give bounded \(F\) on the required contours. The geometric sequence of heights meets each sufficiently late \([T,2T]\). There are \(2X\) upper poles in each occupied octave, and \(\beta_n\uparrow1\). All admissibility assertions now hold for the same \(g\).

\par\medskip\noindent\textbf{Test every fixed smoother.}\enspace

Normalize \(k\) to a probability and translate its support into \([0,L]\). Denote the translated probability by \(\widetilde k\) and write \(K(s)=\int e^{sv}\,d\widetilde k(v)\). For every large \(n\), the tilted probability with density \(e^{\beta_n v}/K(\beta_n)\) relative to \(\widetilde k\) also lies in \([0,h_n]\). Its Fourier moment at \(\gamma\) is \(K(\beta_n+i\gamma)/K(\beta_n)\). Since \(K(\beta_n)\ge1\), \eqref{moment} gives some original node where
\[
 A_n |K(\beta_n+i\gamma)|>e^{Z_n}.
\]
Undoing the translation and normalization changes this lower bound by at most a fixed positive multiplicative factor, because \(\beta_n\) stays bounded.

For the original \(k\), let \(K_{\rm orig}(s)=\int e^{sv}\,dk(v)\). Substitution \(x=u+v\) in the half-line Laplace integral gives the transform of \(g_k\) as \(K_{\rm orig}(s)F(s)\) minus
\[
 \int_{v>0} e^{sv}\int_0^v e^{-sx}g(x)\,dx\,dk(v).
\]
For \(v<0\) the negative part of the inner time interval contributes zero by the extension convention. Fubini is valid on \(\Re s>1\) by compact support and the bound on \(g\). The displayed correction is entire, by integration over compact intervals. Hence the smoothed residue at the node selected in each sufficiently late stage has the asserted lower bound. The real parts tend to \(1\). An expansion of the stated kind would give absolutely summable actual residues above its remainder abscissa, by normal convergence of its partial fractions and holomorphy of the remainder transform there. This contradicts the stage bounds.
\end{proof}

\section*{Scope, further extensions, and assurance}

\paragraph*{Scope and further directions.}
The detection criterion uses one strip and exponential bounds on its left edge and at suitable closing heights. The close-pair example tests fixed positive smoothing in this transform class. It leaves open which additional hypotheses on residues would restore absolute summability after smoothing.

\paragraph*{Research standard, status and verification.}
All proved results in this paper are formalized and verified in Lean. Theorems~\ref{thm:main} and~\ref{thm:pairs} and their supporting results retain candidate status under the author's published research and verification protocol, the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), v2.6, editorial edition 2 \cite{aimr}. The research assurance record in the support archive maps the written and formal proofs to this edition.

\paragraph*{AI assistance and actual human assessment.}
Claude (Anthropic) suggested the investigation. ChatGPT proposed the contour and close-pair approach and formalized the results in Lean, and Codex developed the arguments, prepared the manuscript and verified the formalization. Claude and ChatGPT provided adversarial review. The author directed the research and commissioned the checks. No qualified human mathematical reading is documented.

\paragraph*{Tools and computational resources.}
Lean 4.19.0 checks the proofs with pinned dependencies. The transitive audit found only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The results are analytic. Python checks file identities and runs the replay, and pdfLaTeX builds the documents. Reproducing the proofs with the pinned dependencies available requires no external AI service.

\paragraph*{Reproducibility and supporting material.}
The accompanying Version~1 archive \nolinkurl{Sharp-detection-windows-under-exponential-contour-growth-v1-support.zip} contains the editable sources, claim map, public research assurance record and Verification and Reproducibility Report (\texttt{report.pdf}). Begin with \texttt{README.md} for the file checks, document builds and pinned Lean replay.

\paragraph*{Reuse and declarations.}
Original material is offered under CC0 1.0. Third-party material retains its applicable rights.

\paragraph*{Comments and Corrections.}
Comments, questions and suggested corrections are welcome at \url{https://tally.so/r/XxVr7O}. Please cite the edition and statement or page. Released editions will be preserved and substantive corrections linked to the affected edition.

\end{document}